\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\tp}{\textnormal{\textsc{3-Partition}}}

\newcommand{\tagset}{\{0,1,2,-3\}}
\newcommand{\Part}{\mathcal P}
\newcommand{\Match}{\mathcal M}

\hypersetup{
  pdftitle={Linear targets for 3-Partition with distinct integers},
  pdfauthor={Formal Network Science},
  pdfsubject={The least linear coefficient for hardness of 3-Partition with distinct entries},
  pdfkeywords={3-Partition, NP-completeness, parsimonious reduction, numerical matching, counting partitions}
}

\title[Linear targets for 3-Partition]{Linear targets for 3-Partition with distinct integers}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
Dyer and Frieze asked whether 3-Partition remains NP-hard for targets at most
$m^{2+\varepsilon}$, where $m$ is the number of triples. For repeated entries a linear
bound follows from Yu's work. We prove NP-completeness for distinct integers strictly
between one quarter and one half of the target at every fixed rational ratio of target
to $m$ above $18$. At ratio $18$ every such list with the required total is solvable.
At any fixed smaller ratio the order is bounded.

A large entry near half the target needs two partners near a quarter. Residues force
these triples to solve a numerical matching problem, leaving the middle entries free to
realize the desired list length.

We extend hardness to counting. A second query determines the number of partitions of
the middle. Above ratio $24$ we can instead force a unique middle partition, preserving
every solution.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
Given $3m$ indexed nonnegative integers of total $mT$, can one group the indices into
triples, each of sum $T$? We call $T$ the target. Both the blocks of a partition and
the indices in a block are unordered.

Dyer and Frieze~\cite[Section~6, p.~484]{DF} asked whether this problem remains NP-hard
for targets as small as $m^{2+\varepsilon}$ for every $\varepsilon>0$. Their motivation
was a random model for which they could usually find a partition. The question concerns
the worst case. Repeated values are permitted.

Distinctness puts a lower bound on the target because even the smallest possible
entries must have room to fit. How close can hard instances come to that bound? We
require distinct values and the strict inequalities
\[
                       T/4<a_i<T/2 .
\]
Every block summing to $T$ then has exactly three entries. Call a list \emph{valid} if
it has these properties, length $3m$ and total $mT$. We take $m>0$.

\subsection{The answer}
\begin{mainanswer}
For every fixed rational $c>18$, \tp\ is strongly NP-complete on valid lists with
$T=cm$. At $T=18m$ there is no valid list for even $m$. For odd $m$ the only valid list
up to permutation consists of the $3m$ consecutive integers centered at $6m$, and it
has a partition. For any fixed $c<18$ there are no valid lists with $T=cm$ for
sufficiently large $m$.
\end{mainanswer}

For example, $T=19m$ suffices. The coefficient $18$ is the infimum at which there are
valid instances of arbitrarily large order. At that coefficient the decision problem
reduces to checking validity.

\subsection{Extensions}
The minimum target depends on parity. The amount of space above it determines which
guarantees we can give about the solution count.
\subsubsection*{Which targets occur?}
For even $m$ one can have a solution at $18m-1$ although no valid list exists at $18m$.

\begin{extension}[Attainable targets]\label{ext:attain}
For $m>0$ and an integer $T$, there exists a valid list if and only if
\[
                   T+3(T\bmod 4)\ge18m+6.
\]
Whenever this holds there exists a valid list with a partition. The minimum target is
$18m-3$ for odd $m$ and $18m-1$ for even $m$.
\end{extension}

The construction proving existence also supplies the extra entries we need to reach a
prescribed order in the hardness reduction.

\subsubsection*{Counting close to the packing limit}
Write $\#\tp$ for the number of partitions of indices. A target function below is
positive, integer-valued, polynomially bounded and computable in polynomial time given
$m$ in unary. We give invalid inputs count zero.

\begin{extension}[Prescribed targets]\label{ext:sharp}
Let $T=T(m)\ge18m+m^\delta$ for some fixed $\delta>0$ and all sufficiently large $m$.
On valid lists with this target, decision is strongly NP-complete and counting is
$\#\mathrm P$-complete under deterministic polynomial-time nonadaptive Turing
reductions. The same conclusions hold at $T=cm$ for every fixed rational $c>18$.
\end{extension}

In particular we may take $T=18m+\lceil m^{1/h}\rceil$ for any fixed positive integer
$h$. The counting reduction divides the answer for the constructed list by the answer
for a second list at the same order and target. Both lists are specified before either
answer is known.

\subsubsection*{Preserving each solution}
The factor we divide out counts partitions of the extra entries. A larger target lets
us force their partition. ASP-completeness means completeness for NP search problems
under reductions that give polynomial-time bijections of solution sets with
polynomial-time inverses~\cite{DHL}.

\begin{extension}[Bijections]\label{ext:direct}
Under the hypotheses of Theorem~\ref{ext:sharp} with $24$ in place of $18$, counting is
$\#\mathrm P$-complete under parsimonious reductions and search is ASP-complete.
\end{extension}

\subsubsection*{Repeated entries}
Dropping distinctness removes the packing constraint. When values coincide their
indices still distinguish them.

\begin{extension}[Repetitions]\label{ext:rep}
For every fixed integer $h\ge1$, with repetitions allowed, $T/4<a_i<T/2$ and $m=T^h$,
decision is strongly NP-complete and counting is $\#\mathrm P$-complete under a
polynomial-time reduction using one oracle call and exact division.
\end{extension}

\subsection{Prior work}
For repeated entries, a linear decision bound follows from Yu~\cite[Chapter~3,
Corollary~3]{Yu}. In the restricted numerical matching problem, pairs drawn from two
copies of $1,\ldots,m$ must realize given sums $d_j$ of total $m(m+1)$. We may take
$2\le d_j\le 2m$. A violation makes the input infeasible, so replace it by $(2,2,8,8)$
at $m=4$, which would require both pairs summing to two to use the same entries. Center
the output at $28m$ and use the deviations
\[
 7\left(i-\left\lfloor\frac{m+1}2\right\rfloor\right)+1,\qquad
 7\left(i-\left\lceil\frac{m+1}2\right\rceil\right)+2,\qquad
 -7(d_j-m-1)-3 .
\]
They sum to zero, each has absolute value less than $7m$, and the residues force one of
each kind in every triple of sum $84m$. The equation left over is the prescribed pair
sum. This gives the linear bound with the strict interval. For $m\ge84$ this target is
at most $m^2$.

For distinct entries, Hulett, Will and Woeginger~\cite[Corollary~7]{HWW} prove strong
NP-hardness with target $19q^6$ in their notation. MIT Hardness Group, Demaine, Hall
and Li~\cite[Problem~2 and Theorem~3]{DHL} give a parsimonious reduction to numerical
matching with all entries distinct. Their conversion from matching uses residues modulo
eight. Liu and Meng~\cite[Lemma~4.1]{LM} enforce the strict interval by translation.
Polynomial bounds on the integers in these reductions do not by themselves give a
prescribed linear target.

\subsection{Proof strategy}
Take a matching instance with required sum $t$. Place its entries near the ends of the
allowed interval. An entry just below $T/2$ needs two partners very close to $T/4$.
Their residues distinguish the two matching classes. These forced choices exhaust all
entries near the ends, leaving the middle free for a separate partition.

To make $T/m$ small, we need to put many distinct entries in that middle. A
construction using consecutive low entries and carefully paired complements works down
to the packing limit for the middle itself. It may admit several partitions. We can
measure the resulting factor by changing just the ends of the list, where we substitute
a matching instance with a unique solution.

For the bijection we put the low entries of the middle in adjacent pairs, and choose
the high entries so that these pairs are forced in order. With repetitions, the extra
blocks can instead have identical values throughout each class. This keeps the target
fixed while we increase the number of indices.

\section{Proof of the main theorem}

\subsection{Packing and the equality case}
Put $L=\lfloor T/4\rfloor$, $R=T-4L$ and
\[
                        P=T+3R=4(T-3L).
\]
Subtracting $L$ from every entry leaves positive integers with target $P/4$. The
rounding in $P$ matters near the least possible target.

\begin{lemma}\label{lem:mean}
Every valid list satisfies $6(L+1)+9m-3\le 2T$, or equivalently $P\ge18m+6$.
\end{lemma}
\begin{proof}
The entry of rank $i$ in increasing order is at least $L+i$. Thus
\[
                  mT\ge 3mL+\frac{3m(3m+1)}2 .
\]
Divide by $m$ and rearrange.
\end{proof}

\begin{corollary}\label{thm:subcritical}
For $c<18$ and $T=cm$ every valid list has $m\le 3/(18-c)$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:mean} gives $18m+6\le P\le cm+9$.
\end{proof}

\begin{lemma}\label{lem:filler}
For odd $p>0$ the $3p$ consecutive integers centered at any integer $w$ are distinct,
sum to $3pw$ and have a partition of target $3w$.
\end{lemma}
\begin{proof}
The sum follows by reflection about $w$. Use the construction of Millikan~\cite{Mil}
translated to this interval. Write $p=2k+1$ and let $u=w-(3p-1)/2$ be the first entry.
In three successive runs of $p$ entries use the triples
\[
          u+i,\qquad u+p+j,\qquad u+2p+\ell,
 \qquad j=(i+k)\bmod p,\quad \ell=3k-i-j.
\]
As $i$ ranges from zero to $p-1$, the index $j$ permutes the same range. For $i\le k$,
the sums $i+j$ run from $k$ to $3k$ by twos. For $i>k$, they run from $k+1$ to $3k-1$
by twos. Thus $\ell$ permutes the range as well. The row sum is $3u+3p+3k=3w$.
\end{proof}

\begin{proposition}\label{thm:endpoint}
At $T=18m$ a valid list exists exactly for odd $m$. Every such list has a partition.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:mean}, $3R\ge6$, which rules out even $m$. For odd $m$ we have $R=2$
and equality in the packing estimate. All entries must take their least possible values
by rank. This gives the interval centered at $6m$, whose endpoints satisfy the strict
bounds. Apply Lemma~\ref{lem:filler}.
\end{proof}

\subsection{A solvable middle list}
We want to reserve the low and high ends of the interval for a matching problem. For an
integer margin $D\ge0$ a middle entry must satisfy
\begin{equation}\label{eq:middle}
                   L+D<f<T-2L-D.
\end{equation}
The upper limit comes from subtracting two low entries from $T$. In addition we require $T/4<f<T/2$.

\begin{lemma}\label{lem:middle}
Let $p\ge0$ be an integer. If $P\ge18p+6+12D$, there is a list of $3p$ distinct middle
entries of sum $pT$ with a specified partition of target $T$.
\end{lemma}
\begin{proof}
For $1\le i\le p$ set
\[
 j_i=
 \begin{cases}
 p+1-2i,&2i\le p,\\
 2p+2-(p\bmod 2)-2i,&2i>p .
 \end{cases}
\]
The two runs lie in $1,\ldots,p$ and have opposite parities, so $j$ is a permutation.
Within each run the sums $i+j_i$ strictly decrease. In the first run they are at most
$p$, and in the second at least $p+1$. In both, $2(i+j_i)\le3p+2$.

Use the rows
\[
             x_i=L+D+i,\qquad y_i=L+D+p+j_i,\qquad
             z_i=T-x_i-y_i .
\]
Since $2(T-3L-3D)\ge9p+3$, we have
\[
                2(z_i-L-D-2p)
           =2(T-3L-3D)-6p-2(i+j_i)\ge1 .
\]
Thus every $z_i$ exceeds every $y_i$, and distinct pair sums make the $z_i$ distinct.
All entries exceed $L+D$. Subtracting the companions of each entry from $T$ gives both
upper bounds, since each companion exceeds $T/4$ and $L+D$. For $p=0$ the empty
partition suffices.
\end{proof}

\subsection{Keeping the matching separate}
For a list $f$ write $\Part_T(f)$ for its partitions with target $T$. Given integer
arrays $x,y,z$ indexed by $0,\ldots,r-1$, let $\Match(x,y,z)$ consist of the pairs of
permutations $(\pi,\sigma)$ with
\[
                       x_{\pi(i)}+y_{\sigma(i)}=z_i
                       \quad (0\le i<r).
\]
The third class indexes the blocks. Permuting the blocks is not an additional choice.

Let $t$ be a positive integer and put $D=8t$. Suppose $T-3L\ge3D$, the coordinates of
$x,y,z$ lie in $[0,t)$ and $f$ satisfies~\eqref{eq:middle}. Adjoin to $f$ the entries
\begin{equation}\label{eq:shell}
       A_i=L+8x_i+1,\qquad B_i=L+8y_i+2,\qquad
       C_i=T-2L-(8z_i+3).
\end{equation}
Write $Q(f;x,y,z)$ for this list. The offsets of $A_i,B_i$ above $L$ and the deficits
of $C_i$ below $T-2L$ are strictly between zero and $D$. Every $C_i$ exceeds $L+D$. It
is below $T/2$ since $R\le3$ and its deficit is at least three. The low entries are
below $T/2$ as well, since $L+R=T-3L\ge3D$ and $D\ge8$.

\begin{lemma}\label{lem:separation}
A triple containing $C_i$ has sum $T$ exactly when its other entries are $A_j,B_k$ in
either order with $x_j+y_k=z_i$.
\end{lemma}
\begin{proof}
The offsets above $L$ of the other entries must sum to $8z_i+3<D$. Both are positive,
so only the low entries qualify. Their residues modulo eight after subtracting $L$ must
sum to three, forcing one of each kind. Substitution gives the equation in both
directions.
\end{proof}

\begin{proposition}\label{thm:factor}
The partition set of $Q(f;x,y,z)$ is in bijection with
\[
                       \Match(x,y,z)\times\Part_T(f).
\]
In particular the counts multiply.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:separation} at every $C_i$. These blocks use all the low entries,
so the partner indices give permutations and the remaining blocks partition $f$.
Conversely the permutations specify the blocks containing the $C_i$, and any partition
of $f$ completes them. The constructions are inverse.
\end{proof}

\begin{lemma}\label{lem:normal}
For $x_i=y_i=i$ and $z_i=2i$ there is exactly one pairing.
\end{lemma}
\begin{proof}
Both permutations must fix zero. If both have fixed the indices below $i$, the partners
of $i$ are at least $i$ and sum to $2i$. This forces both to equal $i$.
\end{proof}

\subsection{The input problem}
Use Numerical 3-Dimensional Matching with Distinct Integers~\cite[Problem~2 and
Theorem~3]{DHL}. The source has positive integer classes $a,b,c$ of size $r>0$, all
entries distinct and of total $rt$. Its solutions are $\Match(a,b,d)$ with $d_i=t-c_i$.
We use the strong ASP-completeness assertion for this matching problem. The reductions
in~\cite[proof of Theorem~3, steps 1 to 3]{DHL} give polynomial-time solution
bijections starting from \textsc{3-Sat}, with polynomially bounded numbers. The
triangle partition encodes the assignment by the orientation chosen in each variable
gadget. From the numerical matching one recovers the triangles by inverting the
injective edge labels, then reads these orientations. In the other direction the
assignment fixes the gadget choices and hence the matching. Thus one can use unary
numbers with the solution convention above.

A nonintegral target or an entry at least $t$ makes a nonempty instance impossible.
The following fixed sources allow us to work throughout with $r>0$, an integer $t$
and entries strictly below $t$.

\begin{lemma}\label{lem:sourceFallback}
The classes $(1,2),(3,4),(5,9)$ at $t=12$ have no solution. The singleton classes
$(1),(2),(3)$ at $t=6$ have one solution.
\end{lemma}
\begin{proof}
In the first instance the entry $9$ needs partners of sum $3$, but the least possible
sum is $4$. In the second the only triple has sum $6$.
\end{proof}

Use the first instance for an impossible input and the second if the input is empty.
The distinct positive entries give

\begin{equation}\label{eq:source}
         rt\ge\frac{3r(3r+1)}2,\qquad 2t\ge9r+3
\end{equation}
from the distinct positive entries.

\begin{theorem}[Reduction at an integral target]\label{thm:sharp}
Take a source as above. Put $D=8t$, choose $m>r$ and set $p=m-r$. Suppose
$P\ge18p+6+12D$. For the middle list $f$ of Lemma~\ref{lem:middle} write
\[
       U=Q(f;a,b,d),\qquad V=Q(f;\iota,\iota,2\iota),
                 \qquad \iota_i=i .
\]
Both lists are valid at order $m$ and target $T$. There is a bijection
\[
               \Part_T(U)\ \simeq\ \Match(a,b,d)\times\Part_T(V)
\]
and $|\Part_T(V)|>0$. Thus $U$ is solvable exactly when the source is, and the source
count is $|\Part_T(U)|/|\Part_T(V)|$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:middle} provides a partition of $f$. The margin hypothesis gives
$T-3L\ge3D$. Each of the arrays $a,b,d$ is injective with entries in $[0,t)$, as are
the corresponding arrays for $V$ since $2(r-1)<t$ by~\eqref{eq:source}. The low classes
are separated by residues and the middle separates them from the highs. The totals of
the low offsets and high deficits agree in each list, since $\sum_i(a_i+b_i)=\sum_i
d_i$ and $i+i=2i$. Thus the entries outside the middle sum to $rT$ in each case. This
proves validity. Apply Proposition~\ref{thm:factor} to each list and
Lemma~\ref{lem:normal} to $V$.
\end{proof}

\subsection{An exact linear target}
\begin{corollary}\label{thm:rational}
For positive integers $u>18v$ and $v\ge1$, take $m=12vD$ and $T=12uD$. Then $m>r$,
$T/m=u/v$ and the count quotient holds. If $u>24v$, the same choice of $m,T$
permits a bijection with the source solutions.
\end{corollary}
\begin{proof}
Inequality~\eqref{eq:source} gives $r<D$. For $B=18$ or $24$ with $u>Bv$ we have
\[
                 T-Bm=12(u-Bv)D\ge12D.
\]
At $B=18$, this implies $P\ge18(m-r)+6+12D$ since $r\ge1$.
Apply Theorem~\ref{thm:sharp}. At $B=24$, use $P\ge24(m-r)+12D$ and the
forced construction in Theorem~\ref{thm:direct} below.
\end{proof}

The first list alone gives the decision reduction. Its length and its entries are
polynomial in the unary source size. Membership in NP follows by listing and checking
the blocks. This proves the main theorem.

\section{Proof of Theorem~\ref{ext:attain}. Which targets occur?}

\begin{proposition}\label{thm:attainable}
Fix an index set of size $3m$ with $m>0$. The following conditions are equivalent.
\begin{enumerate}
\item a valid list of target $T$ exists on that set,
\item a valid list of target $T$ with a partition exists there,
\item $P\ge18m+6$.
\end{enumerate}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:mean} gives necessity. Conversely use Lemma~\ref{lem:middle} with $D=0$
and $p=m$, assigning the entries to the given indices in any order.
\end{proof}

\begin{corollary}\label{thm:minimumTarget}
The least possible target, attained by a solvable list, is $18m-3$ for odd $m$ and
$18m-1$ for even $m$.
\end{corollary}
\begin{proof}
Since $R\le3$, Proposition~\ref{thm:attainable} gives $T\ge18m-3$. For odd $m$ this
lower bound has residue three and works. For even $m$ the values $18m-3,18m-2,18m-1$
have residues one, two and three respectively. Only the last meets the criterion.
\end{proof}

Existence at a given order and target leaves room for different answers on individual
lists. At $m=2,T=100$, the entries $26,27,28,38,40,41$ are valid. Any triple with at
most one entry above $30$ has sum at most $96$, and any triple containing at least two
entries above $30$ has sum at least $104$. At the same parameters, $(26,30,44)$ and
$(27,31,42)$ give a solvable list.

\section{Proof of Theorem~\ref{ext:sharp}. Counting at a prescribed target}

The target function can oscillate. It suffices to evaluate it along a geometric
progression.

\begin{proposition}\label{thm:prescribed}
Let $B$ be an integer and $T(m)$ an integer target satisfying $T(m)\ge Bm+m^\delta$
eventually, for a fixed $\delta>0$. Starting at $r+1$, double the order until
\[
                      T(m)-Bm\ge12D.
\]
The first successful order is polynomially bounded in $t$. For $B=18$ the construction
gives the count quotient, and for $B=24$ it gives the bijection.
\end{proposition}
\begin{proof}
Choose $M$ from which the growth bound holds and a positive integer $h$ with
$h\delta\ge1$. Every order at least $M+(96(1+t))^h$ succeeds, since $12D=96t$.
The starting order is below this cutoff by~\eqref{eq:source}. Thus the first
successful trial $m=(r+1)2^j$ satisfies
\[
                m\le 2(M+96^h)(1+t)^h,\qquad j\le\lfloor\log_2 m\rfloor .
\]
For the two choices of $B$ apply Theorems~\ref{thm:sharp} and~\ref{thm:direct},
respectively, using $P\ge T(m)$ and $r\ge1$.
\end{proof}

Under the computational hypotheses of Theorem~\ref{ext:sharp}, evaluating the target
at each trial and writing either output list in unary take polynomial time.

For decision, ask whether $U$ has a partition. For counting, query $U,V$ and divide.
Both answers have at most $1+\log_2((3m)!)$ bits since permutations of the indices
suffice to describe all partitions. The division is therefore polynomial-time. Sorting
each block and ordering blocks by least index gives a unique certificate verifiable in
polynomial time. This proves membership in $\#\mathrm P$. The source reduction from
\textsc{3-Sat} supplies hardness.

\section{Proof of Theorem~\ref{ext:direct}. Forcing the extra blocks}

\subsection{Adjacent pairs}
The partition of the middle in Lemma~\ref{lem:middle} need not be unique. Uniqueness is
easier if we can prescribe the pairs used by the largest entries.

\begin{lemma}\label{lem:forced}
For integers $p,D\ge0$ and $P\ge24p+12D$, define
\[
 x_i=L+D+2i+1,\qquad y_i=x_i+1,\qquad z_i=T-x_i-y_i
 \qquad(0\le i<p).
\]
These rows give $3p$ distinct middle entries with a unique partition of target $T$.
\end{lemma}
\begin{proof}
Take $p>0$, since the empty list has one partition. The smallest $z_i$ exceeds the largest $y_i$ by
\[
                   T-3L-3D-6p+1\ge1 .
\]
Thus all entries are distinct and exceed $L+D$. Each is below $T/2$ and $T-2L-D$ by
subtracting the other members of its row.

Consider the block containing $z_i$, in order of increasing $i$. Once the earlier rows
have been forced, $x_i$ and $x_i+1$ are the smallest unused entries. The partners of
$z_i$ must sum to $2x_i+1$, so both are forced. Induction prescribes all blocks.
\end{proof}

\begin{theorem}\label{thm:direct}
For the matching source, take $m>r$, $p=m-r$, $D=8t$ and $P\ge24p+12D$. With the middle
list of Lemma~\ref{lem:forced}, $Q(f;a,b,d)$ is valid and its partitions are in
bijection with the source pairings.
\end{theorem}
\begin{proof}
We have $T-3L\ge3D$. The boundary entries have the prescribed separation and total $rT$
since the offsets and deficits balance. Lemma~\ref{lem:forced} gives the strict bounds,
distinctness and unique partition in the middle. Proposition~\ref{thm:factor} therefore
gives the bijection.
\end{proof}

Corollary~\ref{thm:rational} and Proposition~\ref{thm:prescribed} give the required
orders. Restriction reads off the permutations from the blocks
containing the high boundary entries. The inverse writes those blocks and inserts the
forced rows. Both operations take polynomial time. Composition with the parsimonious
reductions in~\cite{DHL} gives the hardness assertions of Theorem~\ref{ext:direct}. The
canonical certificates used for Theorem~\ref{ext:sharp} give membership.

\subsection{Padding an arbitrary partition instance}
There is another way to preserve every solution when the input itself is a list for
\tp. The same construction will let us vary the number of triples at a fixed target
when repetitions are permitted.

Let $a_x$ for $x\in I$ be the input values with target $B$, let $J$ index the auxiliary
blocks and choose integers $z_i$ for $i\in J$. For an integer scale $W$ the output has
target $3W$. Retain the original indices and adjoin $A_i,C_i,E_i$ for $i\in J$. The
table gives the value $v$ and an integer charge $f$.
\[
\begin{array}{c|rc}
 \text{index}&v& f\\ \hline
 x   & W+7(3a_x-B) & 0\\
 A_i & W+7z_i+1    & z_i^2\\
 C_i & W+7z_i+2    & z_i^2\\
 E_i & W-14z_i-3   & -2z_i^2
\end{array}
\]
A solution can be specified by the relation $R$ of belonging to
the same block. Equivalently, each row $R(u)$ is a target triple
containing $u$, and $w\in R(u)$ implies $R(w)=R(u)$. These
requirements imply that intersecting rows are identical.

\begin{lemma}\label{lem:zero}
Suppose a charge on the indices sums to zero. For all $i,j,k$, including repeated
indices, assume $v_i+v_j+v_k=b$ implies $f_i+f_j+f_k\ge0$. In any solution with target
$b$ each row has charge zero.
\end{lemma}
\begin{proof}
Summing the charges of the rows counts each index exactly three times.
The resulting sum is zero and each term is nonnegative.
\end{proof}

The residues of $v-W$ come from $\tagset$. The only multisets of
three of these residues summing to zero modulo $7$ are
$\{0,0,0\}$ and $\{1,2,-3\}$. Indeed, with no negative term the
sum is between zero and six. One negative term requires the other
two to sum to three, while two or three negative terms give no
multiple of seven.

\begin{lemma}\label{lem:charge}
Any three output indices of value sum $3W$, even with repetitions, have nonnegative total charge.
\end{lemma}
\begin{proof}
An original triple has zero charge. In the other case write
the triple as $A_i,C_j,E_k$. Then $z_i+z_j=2z_k$, whence
\[
 z_i^2+z_j^2-2z_k^2=\tfrac12(z_i-z_j)^2.
\]
\end{proof}

\begin{lemma}\label{lem:aligned}
Suppose $i\mapsto z_i$ is injective. A triple containing $A_i$,
with value sum $3W$ and zero charge, contains $C_i$ and $E_i$.
\end{lemma}
\begin{proof}
The other indices are $C_j,E_k$ in some order.
The equations $z_i+z_j=2z_k$ and $z_i^2+z_j^2=2z_k^2$ give
$(z_i-z_j)^2=0$, hence $z_i=z_j=z_k$. Apply injectivity.
\end{proof}

\begin{lemma}\label{lem:restriction}
Every output solution restricts to an input solution. No original
index shares a block with a padding index.
\end{lemma}
\begin{proof}
By the residue calculation any triple meeting $I$ lies in $I$.
Its sum is $3W+21(a_x+a_y+a_w-B)$, which equals $3W$ exactly
when $a_x+a_y+a_w=B$.
\end{proof}

\begin{lemma}\label{lem:extension}
Adjoining the blocks $\{A_i,C_i,E_i\}$ to an input solution
gives an output solution.
\end{lemma}
\begin{proof}
Each input block has output sum $3W$ by substitution. Each
adjoined block has sum $3W$ since both its coordinates and its
residue shifts cancel with their indicated coefficients. These
blocks partition the added indices.
\end{proof}

\begin{theorem}\label{thm:bijection}
For injective coordinates, adjoining these blocks is a bijection
from input solutions to output solutions.
\end{theorem}
\begin{proof}
The extension of Lemma~\ref{lem:extension} and the restriction of
Lemma~\ref{lem:restriction} compose to the identity on input
solutions. In any output solution the total charge is zero by
cancellation at each $i$. By Lemmas~\ref{lem:charge}
and~\ref{lem:zero} each block has zero charge.
Lemma~\ref{lem:aligned} therefore prescribes the block of every
$A_i$. This accounts for all padding indices, so restriction
followed by extension recovers the output solution.
\end{proof}

\begin{lemma}\label{lem:total}
If $|I|=3r$, $\sum_{x\in I}a_x=rB$ and $|J|=p$, there are
$3(r+p)$ output indices with value sum $(r+p)3W$.
\end{lemma}
\begin{proof}
The summands $7(3a_x-B)$ sum to zero. Each $i\in J$ adds
three indices of total value $3W$.
\end{proof}

\begin{lemma}\label{lem:linear}
Let $r\ge1$, $p\ge2B$ and let the $a_x$ be distinct in $[0,B]$.
Set $m=r+p$ and take
\[
  W=28m,\qquad J=\{0,\ldots,p-1\},\qquad
  z_i=i-\lfloor p/2\rfloor.
\]
The coordinates are injective. All output values are distinct
and belong to $(21m,42m)$.
\end{lemma}
\begin{proof}
The coordinates are distinct with $|z_i|\le p/2$.
Distinct residues separate the rows of the table, and the value
map within each row is injective. The original deviations from
$W$ are between $-7B$ and $14B$. All deviations have absolute
value at most $7p+3<7m$.
\end{proof}

Thus an arbitrary distinct input in $[0,B]$ of length $3r$ and total $rB$ embeds with
its solution set unchanged at target $84m$ for every $m\ge r+2B$. Writing this list
takes time polynomial in $m$ and the input length. We use the following tags in both
the distinct and repeated cases.

\begin{lemma}\label{lem:tags}
For the matching source replace $a_i,b_i,c_i$ by $8a_i+1,8b_i+2,8c_i-3$, respectively,
and put $B=8t$. The resulting $3r$ distinct entries lie in $[0,B]$ with total $rB$, and
their partitions of target $B$ are in bijection with the matchings.
\end{lemma}
\begin{proof}
The tags of~\cite[proof of Theorem~3]{DHL} separate the classes modulo eight and sum to
zero. The only multiset of three tags with sum zero modulo eight is $\{1,2,-3\}$. Hence
each block has one of each class and the residual equation is the matching equation.
The bounds follow from $1\le a_i,b_i,c_i<t$.
\end{proof}

\begin{corollary}\label{thm:parsimonious}
With $p=16t+84$ and $m=r+p$ the tagged construction gives a valid list at $84m\le m^2$
in bijection with the matching solutions.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:tags} gives $B=8t$, so $p\ge2B$ and $m\ge84$. Lemmas~\ref{lem:total}
and~\ref{lem:linear} give validity. Theorem~\ref{thm:bijection} preserves all the
partitions.
\end{proof}

\section{Proof of Theorem~\ref{ext:rep}. Repeated values}

Put all padding coordinates equal to zero. Each auxiliary class then has a common
value. The interval bounds then hold for arbitrary padding size.

\begin{theorem}\label{thm:repetition}
Let $r\ge1$, $B\ge0$ and $0\le 2a_x\le B$.
For $W=28(r+B)$ and all $z_i=0$, the output values lie in
$(21(r+B),42(r+B))$ for every choice of $J$. The output has a
solution of target $84(r+B)$ if and only if the input has a
solution of target $B$.
\end{theorem}
\begin{proof}
The original deviations are in $[-7B,7B/2]$, and each padding
deviation has absolute value at most three. The equivalence follows
from Lemmas~\ref{lem:restriction} and~\ref{lem:extension}.
\end{proof}

\begin{proposition}\label{thm:multiplicity}
For any integer input, any scale and $|J|=p$ with all coordinates zero, the output
solution set is in bijection with the product of the input solution set and a pair of
permutations of $J$. Its size is $(p!)^2$ times the input count.
\end{proposition}
\begin{proof}
The residue calculation gives only original blocks and blocks with one entry of each
auxiliary type. In the latter every choice of indices has the required sum. Matching
the indices of types $C,E$ independently to those of type $A$ specifies all such
blocks, and reading the partners recovers both permutations.
\end{proof}

\begin{theorem}\label{thm:repeatedSource}
Take the matching source and an integer $h\ge1$. Set
\[
                    T=84(r+32t),\qquad p=T^h-r .
\]
There is a list of length $3T^h$ with total $T^{h+1}$ in the strict interval at target
$T$. It is solvable exactly when the source is, and its count is $(p!)^2$ times the
source count.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:tags} and translate the entries by $B=8t$. This preserves solutions
at the translated target $4B=32t$, and every value is at most half that target. Apply
Theorem~\ref{thm:repetition} at input target $4B$ with $|J|=p$. Lemma~\ref{lem:total}
gives length and total. Proposition~\ref{thm:multiplicity} gives the count.
\end{proof}

The output has polynomial unary size for fixed $h$. For counting, divide by the known
integer $(p!)^2$ of polynomial bit length. Sorting the blocks by their indices still
gives canonical certificates when values repeat. This proves Theorem~\ref{ext:rep}.

\section{Discussion}

\subsection{Mathematical implications and limitations}
The least possible target need not be followed by another feasible target. Once the
target exceeds $18m$ by a positive power of $m$, the worst-case complexity is stable
even if the exact target is prescribed at each order. The Dyer and Frieze model
concerns typical instances. The reductions select lists with a particular distribution
of entries at both ends of the allowed interval, so they give no lower bound on typical
running time.

At $m=3$ and $T=54$, each row below partitions the unique valid interval.
\[
 \begin{array}{lll}
 (14,18,22)& (15,19,20)& (16,17,21)\\
 (14,19,21)& (15,17,22)& (16,18,20).
 \end{array}
\]
The normalization query removes the entire multiplicity of the middle at once. In the
forced construction the low pair sums are four units apart, so their complements occupy
a longer interval.

\subsection{Open questions and promising directions}
What is the complexity at $T=18m+O(1)$? If the sorted entries are $L+i+e_i$ then $0\le
e_1\le\cdots\le e_{3m}$ and
\[
                   \sum_i e_i=\frac m4(P-18m-6).
\]
With bounded excess, these nonnegative displacements have bounded average. In
particular $e_{3m-k}$ is at most their sum divided by $k+1$ for $0\le k<3m$. A
reduction would have to encode the instance under this constraint. Conversely an
algorithm could try to exploit the long consecutive runs forced by the bound.

Can a parsimonious reduction work at every rational slope above $18$? Pairing the
smallest unused values forces the complementary entries to be spread out. A different
way of forcing a partition would have to fit a denser set into the middle, or couple
the middle choices to the matching. Even at $T=18m$ the decision argument does not
evaluate the number of partitions of the odd interval.

\subsection{AI usage}
AI systems searched the literature, developed the reductions and proofs, wrote the
manuscript and Lean code, and performed independent mathematical reviews and finite
checks. No human verification or understanding of the proofs is claimed.

\subsection{Lean formalization}
The Lean~4 development~\cite{lean} represents a partition by its same-block relation.
Two indices in the same block have identical rows. Each row gives the index itself and
distinct partners whose entries sum with its own to the target. This representation
retains labels at repeated values without ordering the blocks.

The proofs cover the packing estimate, the attainable targets, the endpoint and the
finite constructions for arbitrary integral targets under their displayed inequalities.
The factorization gives equivalences of solution sets, including the positive
normalization count and its exact quotient. The forced construction gives a bijection.
The tagged construction includes the exact factorial multiplier for repeated entries.

For fixed ratios the formalization verifies the order and target. For prescribed
targets it proves termination and a polynomial bound on the first successful doubling
trial. It checks the fixed instances used for preprocessing. The source hardness
theorem, the preprocessing algorithm, bit complexity and complexity conclusions
are manuscript arguments. A finite test program enumerates partitions independently by
taking the block of the least unused index.

\end{document}